\documentclass[12pt,oneside]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[paperwidth=170mm,paperheight=240mm,left=22mm,right=22mm,top=22mm,bottom=23mm,headheight=16pt,headsep=5mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem,fancyhdr}
\usepackage[unicode,bookmarksnumbered]{hyperref}
\definecolor{ink}{RGB}{20,49,78}
\definecolor{sea}{RGB}{0,95,92}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,pdftitle={Generalized Hamming weights of Grassmann codes and Schubert unions},pdfauthor={David Ganz},pdfsubject={Finite geometry and coding theory},pdfcreator={LaTeX}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\cH}{\mathcal H}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cP}{\mathcal P}
\newcommand{\Gr}{\mathrm{Gr}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\rk}{\mathrm{rank}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\codim}{\mathrm{codim}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Generalized Hamming weights\\[3pt]of Grassmann codes and\\[3pt]Schubert unions\par}
\medskip
{\large David Ganz\par}
\end{center}
\begin{abstract}
For each codimension, a linear section of a Grassmannian over a finite field with the largest possible number of rational points can be chosen to be a Schubert union. This proves the Schubert union conjecture of Hansen, Johnsen and Ranestad. We prove a simultaneous version for nested sections and give a finite optimization formula for every generalized Hamming weight of every Schubert union code. The formula extends to tensor products.

We count matrices before passing to their row spaces. Varying one column at a time separates the coordinate blocks of a linear section. Varying two columns together and comparing the ranks of restricted alternating forms allows us to shift the resulting family of minors. Both steps preserve inclusion and work over every finite extension at once.

For the code of $k$-planes in $m$ dimensions, with $2\le k\le m-2$, we give explicit formulas at both ends of the hierarchy through distance $2\max(k,m-k)-1$ from the endpoints. We compute the hierarchy for three-planes in six dimensions and show that a complete flag of optimal subcodes need not exist.
\end{abstract}

\section{The extremal problem}\label{intro}

How many $k$-dimensional subspaces of $\F_q^m$ can satisfy $r$ independent linear equations in their maximal minors? One can choose the equations to be coordinate equations. In fact one can choose them so that the answer is a sum of powers of $q$, one for each member of an order ideal of prescribed size. The difficulty is to compare these particularly simple sections with \emph{arbitrary} linear equations over the same finite field.

Here is a precise version. Write $[m]=\{1,\ldots,m\}$ and put
\[
 \cP=\cP(k,m)=\{(s_1,\ldots,s_k):1\le s_1<\cdots<s_k\le m\}.
\]
We regard its elements as sets or increasing tuples as convenient. Order them componentwise. An \emph{ideal} $I$ contains every element below each of its members. A \emph{filter} is the complementary notion with the order reversed. Set
\begin{equation}\label{rankdef}
 \omega(S)=\sum_{i=1}^k(s_i-i),\quad
 \delta=k(m-k),\quad N=\binom mk,\quad
 P_I(z)=\sum_{S\in I}z^{\omega(S)}.
\end{equation}
The sum also makes sense for arbitrary subsets of $\cP$. In particular $P_{\cP}(q)$ is the Gaussian binomial coefficient.

Let $E=\bigwedge^k\F_q^m$, with standard exterior basis $(e_S)_{S\in\cP}$. For $I\subseteq\cP$ write $E_I=\Span\{e_S:S\in I\}$. Denote by $G$ the set of rational points of $\Gr(k,m)$, with its Pl\"ucker embedding in $\PP(E)$. For an ideal $I$, put $X_I=G\cap\PP(E_I)$. We use $\PP(0)=\varnothing$. Section~\ref{cells} recalls why $X_I$ is a union of Schubert varieties for the standard flag and
\[
             \abs{X_I}=P_I(q),\qquad \langle X_I\rangle=\PP(E_I).
\]

\begin{theorem}[Extremal sections]\label{ext}
Let $I$ be any ideal in $\cP(k,m)$ with $1\le k\le m$. For $0\le t\le |I|$,
\begin{equation}\label{extform}
 \max_{\substack{W\le E_I\\\dim W=t}}
       \abs{X_I\cap\PP(W)}
   =\max_{\substack{J\subseteq I\ \mathrm{ideal}\\ |J|=t}} P_J(q).
\end{equation}
In particular, for $I=\cP$, a Schubert union attains the maximum for every spanning dimension.
\end{theorem}

Throughout, spanning dimensions are vector dimensions. Thus for $t>0$ the projective dimension on the left is $t-1$. The assertion for the full Grassmannian is the conjecture of Hansen, Johnsen and Ranestad \cite{HJR,HJRlong,HJR2}, stated explicitly as Conjecture~2.6 in \cite{GJPP}. The case $k=2$ was proved by Ghorpade, Johnsen, Patil and Pillai \cite{GJPP}, using Patil's description by strict subtableaux \cite{Patil}. Our proof applies to all $k$ and permits a prescribed containing Schubert union.

\subsection{Weights and the finite optimization}

Take as columns of a matrix representatives of the points in $X_I$ in the basis of $E_I$. Its row space is the Schubert union code $C_I$. For $I=\cP$ write $C(k,m)$. The $r$th generalized Hamming weight $d_r$ of a linear code is the least size of the union of the supports of the words of an $r$-dimensional subcode \cite{Wei}. Set $d_0=0$.

\begin{corollary}\label{weights}
For $0\le r\le |I|$,
\begin{align}
 d_r(C_I)
 &= P_I(q)-\max_{\substack{J\subseteq I\ \mathrm{ideal}\\ |J|=|I|-r}} P_J(q)
       \label{mainwt}\\
 &= \min_{\substack{A\subseteq I\ \mathrm{filter\ in}\ I\\ |A|=r}}
                         \sum_{S\in A} q^{\omega(S)}. \label{filterwt}
\end{align}
The evaluation of the $r$ coordinate functionals indexed by a minimizing filter spans an optimal subcode.
\end{corollary}

The filter in \eqref{filterwt} is relative to $I$. For the full Grassmannian the map
\[
     S\longmapsto S^*=(m+1-s_k,\ldots,m+1-s_1)
\]
reverses order and sends $\omega$ to $\delta-\omega$. Consequently
\begin{equation}\label{dualorder}
  d_r(C(k,m))=\min_{\substack{H\subseteq\cP\ \mathrm{ideal}\\ |H|=r}}
                         \sum_{S\in H}q^{\delta-\omega(S)}.
\end{equation}
For example, among the ideals of size six in $\cP(3,6)$ the optimum in \eqref{dualorder} has ranks $0,1,2,2,3,4$. The sixth weight is
\[
                 q^9+q^8+2q^7+q^6+q^5 .
\]
An optimal fourth weight requires ranks $0,1,2,3$. Although the two lists of ranks are compatible as multisets, the corresponding optimal ideals cannot be nested. This distinction leads to a flag problem.

\subsection{Uniformity of the replacement}

For a subspace $W\le E$ and an extension $K=\F_{q^a}$ denote by $Z_K(W)$ the number of $K$-rational Grassmannian points in the projectivization of $W\otimes_{\F_q}K$. The following stronger statement is the form used in the proof.

\begin{theorem}[Simultaneous compression]\label{sim}
There is a map $W\mapsto J(W)$ from the subspaces of $E$ to the ideals of $\cP$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $|J(W)|=\dim W$ and $J(E_I)=I$ for every ideal $I$.
\item If $W_1\subseteq W_2$ then $J(W_1)\subseteq J(W_2)$.
\item For every finite extension $K$ of $\F_q$,
\[
                       Z_K(W)\le P_{J(W)}(|K|).
\]
\end{enumerate}
\end{theorem}

In particular a single flag of arbitrary sections can be replaced by a flag of Schubert unions with at least as many rational points at each step. This works even if the point counts are taken over different extensions at different steps. The map need not preserve intersections or sums. Its order preservation is enough to detect exactly when a chain of optimal subcodes exists.

Our argument uses only finite linear algebra. First sample a matrix without any condition on its rank. Its columns are then statistically independent, and the cost of passing to subspaces can be computed exactly. Separate the coordinates that involve one chosen column from those that omit it. A coset count removes the dependence of one group of coordinates on the other. Repeating this operation yields a coordinate space. We can then move the forbidden minors toward larger indices. The equations involving \emph{both} of two moving columns survive the move, and those equations are coupled. A rank inequality for one alternating form, applied to all linear combinations of these equations, controls the coupling.

\subsection{Connection with earlier work}

Ryan's papers \cite{Ryan,Ryan2} and the work of Ryan and Ryan \cite{RR} studied Grassmannian codes in the binary setting. Nogin \cite{Nogin} obtained the minimum distance and initial higher weights over finite fields. Ghorpade and Lachaud \cite{GL} gave further proofs and introduced a conjecture on the minimum distance of Schubert codes. The interpretation of higher weights by projective sections belongs to the general theory of projective systems \cite{TV,TVN}. In that language a precise choice of the span is important for a reducible system such as $X_I$.

Hansen, Johnsen and Ranestad \cite{HJR,HJR2} studied the spans, rational point counts and duality of Schubert unions. Their geometric optimization gives the right side of \eqref{extform} in the full case as a lower bound for the left. Ghorpade, Patil and Pillai \cite{GPP} used decomposable subspaces of exterior powers to study the transitions beyond the initial and terminal weights. For $k=2$ the strict subtableaux of \cite{GJPP} are exactly the ideals used here in triangular coordinates. The present argument compares arbitrary sections with such combinatorial candidates before optimizing the candidates.

Ghorpade and Tsfasman \cite{GT} derived formulas for lengths and dimensions of Schubert codes and treated Schubert divisors. Xiang \cite{Xiang} proved the minimum distance conjecture. Ghorpade and Singh \cite{GS} gave another proof and studied the words attaining it. Pi\~nero \cite{Pin} obtained the minimum distance for Schubert unions and studied their dual codes using incidence geometry. The recent classification of minimum Schubert codewords and second-minimum Grassmann codewords by Khaneja and Singh \cite{KS} concerns the weights of individual words. Optimizing the support of a subspace gives a different invariant. For instance $d_2$ measures the union of the supports of two independent words.

\subsection{Further results and scope}

Sections~\ref{cells}--\ref{proofs} prove the three assertions above. Section~\ref{gains} describes the gain in each compression and gives tests for equality. Sections~\ref{ends} and \ref{schub} give formulas at the ends of the hierarchy and determine when the corresponding elementary bounds are sharp for individual Schubert varieties. Section~\ref{flags} treats flags of subcodes. Section~\ref{products} extends the comparison to products. Sections~\ref{alg} and \ref{tables} give finite recurrences and worked hierarchies. Section~\ref{dual} derives the dual weights and a related extremal problem for sets of points.

The optimization in \eqref{mainwt} involves a finite poset independent of the field size. Its cardinality can be large. We give explicit ranges and recurrences without asserting a polynomial-time algorithm for the general optimization. Nor does existence of an optimal coordinate section imply that every optimal section is itself a coordinate section in a fixed basis.

\section{Counting planes and subcodes}\label{cells}

\subsection{A right-to-left echelon convention}

Write $V=\F_q^m$ and $V_j=\Span(e_1,\ldots,e_j)$, where $V_0=0$. For a $k$-plane $L$ put
\[
 S(L)=\{j:\dim(L\cap V_j)>\dim(L\cap V_{j-1})\}.
\]
Each jump is one, so $S(L)\in\cP$. For $S=(s_1,\ldots,s_k)$ let $\Omega_S$ be the Schubert variety defined by
\[
                \dim(L\cap V_{s_i})\ge i\quad(1\le i\le k).
\]
Let $\Omega_S^\circ$ be the cell $S(L)=S$. The cells and their relation to the Pl\"ucker embedding are classical \cite{KL,HJR,GT}. We give the count to fix which powers of $q$ enter our formulas.

\begin{lemma}\label{echelon}
For any field $K$ and any $k$-plane $L\le K^m$, the Pl\"ucker coordinate at $S(L)$ is nonzero. Every other nonzero coordinate is indexed by a set $T\le S(L)$. Moreover, over a finite field $K$ the cell $\Omega_S^\circ$ contains $|K|^{\omega(S)}$ points.
\end{lemma}
\begin{proof}
Write $S(L)=(s_1,\ldots,s_k)$. For $i$ increasing, choose $v_i\in L\cap V_{s_i}$ with entry one at $s_i$ and entries zero at all $s_j$ with $j<i$. This is possible by the jump and subtraction of the earlier vectors. Two choices would differ by a vector of $L\cap V_{s_i-1}$ vanishing at all earlier pivots. The earlier vectors are a basis of this intersection, so the choice is unique.

Take the $v_i$ as rows. The pivot columns form the identity. If $t_i>s_i$ for some $i$, the first $i$ rows of the minor on $T$ can use only the first $i-1$ selected columns. Its determinant is therefore zero. Conversely, each assignment of the $s_i-i$ free entries of row $i$, those strictly to the left of its pivot and outside earlier pivot columns, yields a valid matrix. The largest pivot involved in a nonzero row combination is the last nonzero position of that combination. Hence the jump set is $S$, and uniqueness proves the count.
\end{proof}

The definition of $\Omega_S$ now gives
\[
                   \Omega_S=\coprod_{T\le S}\Omega_T^\circ
\]
on field-valued points. If $I$ is any ideal, Lemma~\ref{echelon} implies
\begin{equation}\label{idealunion}
 X_I=\coprod_{S\in I}\Omega_S^\circ
     =\bigcup_{S\in\max I}\Omega_S
\end{equation}
on rational points. Indeed, membership in $\PP(E_I)$ forces the nonzero pivot coordinate to belong to $I$. In the other direction all nonzero coordinates are at or below the pivot. Each $e_S$ with $S\in I$ represents a coordinate plane of $X_I$, proving the span assertion. These arguments apply unchanged to finite extensions.

\begin{example}\label{orientation}
For $k=2$ and $m=4$ take $S=(2,4)$. The matrices of the cell are
\[
                   \begin{pmatrix}a&1&0&0\\b&0&c&1\end{pmatrix}.
\]
The only coordinate forced to vanish by the principal ideal $\dn S$ is the one on $\{3,4\}$. Thus the cell has $q^3$ points, and the whole section has
\[
                1+q+2q^2+q^3
\]
points. The coordinate equation picks out all planes meeting $V_2$ in a line or more. The remaining cell, indexed by $(3,4)$, has $q^4$ points.
\end{example}

\subsection{Counting before quotienting by row operations}

Work temporarily over a finite field $K$ of size $Q$. For a $k$ by $m$ matrix $A$ write
\[
             p(A)=\sum_{S\in\cP}\det A_S\,e_S,
\]
where the selected columns occur in increasing order. If $A$ has rank $k$, the vector $p(A)$ spans the Pl\"ucker line of its row space. Otherwise it vanishes.

Give all matrices equal probability. Put $D_{k,m}(Q)$ equal to the number of matrices of rank strictly less than $k$. Counting successive independent rows gives
\begin{align*}
 D_{k,m}(Q)&=Q^{km}-\prod_{i=0}^{k-1}(Q^m-Q^i),\\
 \abs{\GL_k(K)}&=\prod_{i=0}^{k-1}(Q^k-Q^i).
\end{align*}
Every $k$-plane is represented by precisely $\abs{\GL_k(K)}$ ordered bases. For a subspace $W\le E$ we abbreviate its scalar extension by $W_K$. We obtain
\begin{equation}\label{ordered}
 Q^{km}\Pr\{p(A)\in W_K\}
      =D_{k,m}(Q)+\abs{\GL_k(K)} Z_K(W).
\end{equation}
The first term is independent of $W$. Thus it suffices to increase the probability on the left without changing the dimension of $W$.

Setting $W=E$ in \eqref{ordered} and using the cell count gives the two familiar descriptions of the length
\begin{equation}\label{length}
 n=\abs{G}=\prod_{i=0}^{k-1}\frac{q^m-q^i}{q^k-q^i}
                 =P_{\cP}(q).
\end{equation}
This also verifies the normalization at the opposite extreme. With $W=0$ all matrices counted on the left of \eqref{ordered} are deficient.

\subsection{Annihilators and support}

Choose $p_L\in E_I$ spanning the line of each $L\in X_I$. The map
\[
 \operatorname{ev}_I:E_I^*\longrightarrow \F_q^{X_I},
 \qquad f\longmapsto (f(p_L))_{L\in X_I}
\]
is injective by the coordinate planes. Its image has length $P_I(q)$ and dimension $|I|$. Changing the representatives rescales coordinates independently, so the subcode support problem is unchanged.

For $D\le C_I$, put
\[
 W(D)=\{v\in E_I:f(v)=0\ \text{for all } f\in\operatorname{ev}_I^{-1}(D)\}.
\]
Then $\dim W(D)=|I|-\dim D$, and
\begin{equation}\label{ann}
      |\supp D|=P_I(q)-|X_I\cap\PP(W(D))|.
\end{equation}
Every subspace $W\le E_I$ occurs exactly once, with inverse given by evaluation of its annihilator. This is the section interpretation of higher weights \cite{TV}. It reverses inclusion. A nested sequence of subcodes becomes, in reverse order, a nested sequence of subspaces of $E_I$.

For $J\subseteq I$ an ideal, $W=E_J$ corresponds to the coordinate functions in $I\setminus J$. More explicitly, the support of their span is the disjoint union of the cells indexed by $I\setminus J$. At a point whose pivot lies there the pivot function is nonzero, and at a point with pivot in $J$ all these functions vanish. This statement is about the support of the \emph{span}. An individual coordinate function in this basis may be nonzero on several of those cells.

\section{Separating the columns}\label{separate}

Fix a column index $i$. Partition the exterior basis into the sets omitting $i$ and those containing $i$. Let $E_0,E_1$ be their respective spans and write $\pi_0:E_0\oplus E_1\to E_0$ for the projection. For $W\le E$, define
\begin{equation}\label{split}
                 B_i(W)=\pi_0(W)\oplus(W\cap E_1).
\end{equation}
Both summands are viewed in their original coordinate blocks. Rank-nullity gives $\dim B_i(W)=\dim W$. This operator preserves inclusion, fixes every coordinate space and commutes with extension of scalars. The last assertion follows by solving the defining linear systems over the base field.

\begin{lemma}[One column]\label{onecol}
For every $W\le E$ and every finite extension $K$,
\[
                          Z_K(B_i(W))\ge Z_K(W).
\]
\end{lemma}
\begin{proof}
Use \eqref{ordered}. Condition on all columns of $A$ except column $i$. With $x\in K^k$ denoting the missing column, the vector of minors has the form
\[
                              (u,Lx).
\]
Here $u$ is fixed and $L:K^k\to(E_1)_K$ is linear because each minor using $i$ is linear in $x$. As $x$ varies uniformly, $Lx$ is uniform on $M=\im L$. This holds also when $M=0$.

Write $W_0=\pi_0(W_K)$ and $W_1=W_K\cap(E_1)_K$. For $u\notin W_0$ both membership probabilities are zero. Otherwise choose $z$ with $(u,z)\in W_K$. Before the replacement the admissible second components form the coset $z+W_1$. After the replacement they form $W_1$. The two conditional probabilities are
\[
              \frac{\abs{M\cap(z+W_1)}}{\abs M},
              \qquad
              \frac{\abs{M\cap W_1}}{\abs M}.
\]
The first numerator is zero or equal to the second by translation. Averaging proves the claim.
\end{proof}

A key feature is that the replacement uses only $W$ and the choice of the column. The sampled matrix never enters its definition. In particular a single replacement works at all extension degrees.

\begin{lemma}[Complete separation]\label{allcol}
Choose any order of $[m]$ and apply the operators $B_i$ once each in that order. The final space is $E_{A(W)}$ for a family $A(W)\subseteq\cP$ of size $\dim W$. The resulting map on subspaces is inclusion preserving and fixes coordinate spaces.
\end{lemma}
\begin{proof}
After processing a set of columns, group the basis coordinates according to their full pattern of membership in those columns. Inductively the current subspace is the direct sum of its parts in these blocks. In \eqref{split} both the projection and the intersection distribute over a direct sum in disjoint earlier blocks. Thus the operation on the next column refines the partition and preserves the assertion. After all columns each block has a single coordinate. The remaining statements follow from the corresponding properties of every $B_i$.
\end{proof}

\subsection{Recovering the coordinate family by elimination}

The family $A(W)$ has a direct description. Order columns of a basis matrix for $W$ by the membership patterns above, comparing bits in the processing order with omission before inclusion. The pivot columns of row elimination from left to right are $A(W)$. Indeed the first block of pivots comes from the projection onto the omitting coordinates. After clearing that block, the remaining rows have zero projection and form a basis of the intersection in \eqref{split}. Apply the argument inside each block in the chosen order. This description gives an ordinary elimination method for the first stage of compression.

\begin{example}\label{mixed}
In $E=\bigwedge^2\F_q^4$ consider the vector hyperplane
\[
                         p_{12}+p_{34}=0 .
\]
Separate column $4$. Every vector in the omitting block can be extended to the hyperplane by choosing $p_{34}=-p_{12}$. If the omitting block is zero the remaining condition is $p_{34}=0$. The replacement is therefore the hyperplane of Example~\ref{orientation}.

There is a strict gain. With the first three columns $a,b,c\in\F_q^2$ fixed, the new condition on the fourth column $x$ is $\det(c,x)=0$, and the old one is $\det(c,x)=-\det(a,b)$. The counts differ precisely if $c=0$ and $a,b$ are independent. For each of the $\abs{\GL_2(\F_q)}$ such triples the gain is $q^2$ choices of $x$. By \eqref{ordered} the section gains $q^2$ points. Thus the original hyperplane has $1+q+q^2+q^3$ points on the Grassmannian. This computation works also over the binary field.
\end{example}

The operation has so far treated one column at a time. It can land on an arbitrary coordinate space, even when all points come from a single Grassmannian. To obtain the powers of $q$ in \eqref{extform}, we still need the coordinate family to be an ideal.

\section{Moving pairs of indices}\label{pairs}

For a coordinate space $E_A$, write $\cH=\cP\setminus A$. The equations on a matrix $M$ are
\[
                           \det M_S=0\quad(S\in\cH),
\]
where we will move the forbidden family $\cH$ \emph{upward}. This direction matches the rightmost pivots used in Section~\ref{cells}.

Fix $i<j$. Each set $R\subseteq[m]\setminus\{i,j\}$ of size $k-1$ indexes a pair $R+i,R+j$, where $R+i$ abbreviates $R\cup\{i\}$. On the forbidden family replace a lone occurrence of $R+i$ by $R+j$. If both are present or only $R+j$ is present, keep them as they are. Leave all sets using neither or both of $i,j$ unchanged. Denote the new family by $S_{ij}\cH$. This is the usual set shift, with the indices ordered in the direction just specified \cite{Frankl}.

Each operation preserves cardinality and is monotone for inclusion of families. Indeed, in a pair, the new membership bits in order $i,j$ are the minimum and maximum of the old ones. The issue is whether it also preserves the required inequality on the number of matrices. We first isolate two linear algebra facts.

\subsection{Multiple bilinear equations}

Let $P,Q$ be subspaces of a finite dimensional space $D$ over a finite field $K$ of size $Q_0$. For a bilinear form $B$ write $\rk B|_{P\times Q}$ for the rank of the map $P\to Q^*$ obtained by restriction. The following identity makes it possible to keep all equations involving both moving columns.

\begin{lemma}\label{character}
For any list $B_1,\ldots,B_u$ of bilinear forms on $D$, put $B_\lambda=\sum_{\nu=1}^u\lambda_\nu B_\nu$. The fraction of $(x,y)\in P\times Q$ satisfying every equation $B_\nu(x,y)=0$ is
\begin{equation}\label{charid}
     \frac{1}{Q_0^u}\sum_{\lambda\in K^u}
             Q_0^{-\rk B_\lambda|_{P\times Q}} .
\end{equation}
The identity permits repetitions and zero forms.
\end{lemma}
\begin{proof}
Choose a nontrivial additive character $\psi$ of $K$. For instance, compose a nonzero linear functional to the prime field with a nontrivial character of that field. For $z\in K$ the average of $\psi(az)$ over $a\in K$ is one if $z=0$ and zero otherwise. For $z\ne0$ this follows by translating the sum by an $a_0$ with $\psi(a_0z)\ne1$.

Multiply the $u$ identities and take the average over $P\times Q$. For fixed $\lambda,x$, averaging first in $y$ gives one when $B_\lambda(x,-)$ vanishes on $Q$ and zero otherwise, since a nonzero $K$-linear functional onto $K$ has equal fibers. The fraction of $x$ in that kernel is exactly the power of $Q_0$ in \eqref{charid}.
\end{proof}

\subsection{The restriction rank inequality}

\begin{lemma}\label{ranklem}
Let $U,V$ be subspaces of a finite-dimensional space $D$ over any field and let $C=U\cap V$. For an alternating bilinear form $B$ on $D$,
\begin{equation}\label{tworank}
          \rk B|_{C\times(U+V)}
                  \le \rk B|_{U\times V}.
\end{equation}
\end{lemma}
\begin{proof}
Choose complements $U=C\oplus U'$ and $V=C\oplus V'$. In bases using the same basis of $C$, the matrix on $U\times V$ is
\[
                         M=\begin{pmatrix}D_0&E_0\\F_0&G_0\end{pmatrix}.
\]
On $C\times(U+V)$, in column order $C,U',V'$, it is
\[
                         [D_0,\ -F_0^{\mathsf T},\ E_0].
\]
The sign and transpose use $B(x,y)=-B(y,x)$, which follows by expanding $B(x+y,x+y)=0$, including in characteristic two.

Project the column space of $M$ to its top rows. Its image has dimension $\rk[D_0,E_0]$. The kernel contains the part of the first column block with zero top rows. Hence
\begin{align*}
 \rk M
 &\ge \rk[D_0,E_0]
      +\rk\begin{bmatrix}D_0\\ F_0\end{bmatrix}-\rk D_0\\
 &=\rk[D_0,E_0]+\rk[D_0,-F_0^{\mathsf T}]-\rk D_0.
\end{align*}
Here $D_0^{\mathsf T}=-D_0$. The two column spaces measured by the positive terms on the last line both contain the column space of $D_0$. Their sum is the column space of $[D_0,-F_0^{\mathsf T},E_0]$. The dimension formula gives \eqref{tworank}.
\end{proof}

The inequality is needed for \emph{every} linear combination of the forms. Comparing their individual ranks alone would not control the common zero set. Alternation gives the same transpose relation for every combination.

\subsection{The count under a shift}

\begin{proposition}\label{shift}
For a uniformly random $k$ by $m$ matrix $M$ over a finite field and any $\cH\subseteq\cP$,
\begin{multline}\label{shiftinequality}
 \Pr\{\det M_S=0\text{ for all }S\in\cH\}\\
 \le\Pr\{\det M_S=0\text{ for all }S\in S_{ij}\cH\}.
\end{multline}
\end{proposition}
\begin{proof}
Freeze all columns other than columns $i,j$. Let $x$ be column $j$ and $y$ column $i$, so that a moved equation becomes a condition on $x$. If a forbidden minor using neither column is already nonzero, both sides have conditional probability zero. Suppose every such condition holds.

A minor using just one of the two columns is, up to sign, a linear functional of that column indexed by $R$. Use the determinant with the variable column last to fix its sign. Let $\cA$ be the list of $R$ giving equations on $x$ and $\cB$ the corresponding list on $y$. Write $U,V$ for the common kernels of the respective lists. After the shift the lists are $\cA\cup\cB$ and $\cA\cap\cB$. Their common kernels are therefore
\[
                        C=U\cap V,\qquad T\supseteq U+V .
\]
The inclusion can be strict since an equation can be implied by a list without occurring in it.

The forbidden minors using both columns give alternating forms $B_\nu(x,y)$, unchanged by the shift. It suffices to count their common zeros on $C\times(U+V)$, a subset of $C\times T$. The identity
\[
                  |C|\,|U+V|=|U|\,|V|
\]
makes the comparison one of fractions. By Lemma~\ref{character} these fractions are averages of negative powers of the field size indexed by the same $\lambda$. Each term for $C\times(U+V)$ is at least the corresponding term for $U\times V$ by Lemma~\ref{ranklem}. This proves the desired inequality for every frozen configuration. Averaging removes the conditioning.
\end{proof}

\begin{example}\label{skew}
Take $k=2,m=4$ and forbid the three minors on $12,34,14$, writing $ab$ for $\{a,b\}$. Shift from $1$ to $4$. The new list is $24,34,14$. Fix independent columns $2$ and $3$. Before the shift the first column must lie on the line of column $2$ and the fourth on that of column $3$. Their determinant vanishes for $2q-1$ pairs. Afterwards the fourth column is zero and the first is free, giving $q^2$ pairs. Here $C=0$ and $U+V=\F_q^2$, so the gain comes entirely from \eqref{tworank}. Ignoring the condition on $14$ would give equal counts in this configuration.
\end{example}

\section{The replacement map and its consequences}\label{proofs}

\begin{proof}[Proof of Theorem~\ref{sim}]
Fix once and for all an order of the columns and an order of the pairs $i<j$. Use Lemma~\ref{allcol} to pass from $W$ to $E_{A(W)}$. By Lemma~\ref{onecol} this does not decrease any of the counts $Z_K$. Start with $\cH=\cP\setminus A(W)$ and apply all upward shifts in the chosen pair order, repeating full passes.

A changed set $S$ strictly increases $\omega(S)$, and
\[
                      0\le \sum_{S\in\cH}\omega(S)\le N\delta .
\]
Thus $N\delta+1$ passes suffice for every starting family, including the cases of a singleton poset and the empty family. A pass with no change means that all shifts already fix the family. Using a common number of passes makes the composition the same for all inputs.

The final forbidden family is a filter. Indeed if $S\le T$, start at the last coordinate and replace $s_i$ by $t_i$ successively in decreasing order of $i$. At each strict increase the new index is free, since the later indices have already been raised to their final values. Stability under the pair shift forces the new set to belong to the family whenever the old one did. Write $J(W)$ for the complement of the final forbidden family. It is an ideal.

Cardinality was preserved at every shift. The two complement operations reverse inclusion twice, and every individual shift preserves inclusion. A coordinate space of an ideal was already fixed by complete separation and its forbidden filter is stable. Finally Proposition~\ref{shift} and \eqref{ordered} compare the point counts at each step over any $K$. Equation~\eqref{idealunion} gives the final count $P_{J(W)}(|K|)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ext} and Corollary~\ref{weights}]
If $W\le E_I$, then $J(W)\subseteq J(E_I)=I$. Moreover the points of $G$ in $\PP(W)$ already lie in $X_I$. Theorem~\ref{sim} bounds their number by the right side of \eqref{extform}. Every candidate $J$ there gives a subspace $E_J$ with exactly $P_J(q)$ points on $X_I$. This proves equality. The admissible set is nonempty for each $t$, since one can remove maximal elements from $I$ one at a time. Now apply \eqref{ann} and take complements inside $I$.
\end{proof}

\subsection{An exact probability for random minors}

One can state the result without projective coordinates. Set
\[
                       c_{q,k}=\prod_{i=1}^k(1-q^{-i}).
\]
Let $A$ be a uniformly sampled $k$ by $m$ matrix over $\F_q$. For $0\le r\le N$ one has
\begin{multline}\label{random}
 \max_{\substack{W\le E\\\codim W=r}}\Pr\{p(A)\in W\}\\
   =1-c_{q,k}\min_{\substack{H\subseteq\cP\ \mathrm{ideal}\\ |H|=r}}
                                   \sum_{S\in H}q^{-\omega(S)} .
\end{multline}
In fact the probability outside $W$ equals the number of planes outside $\PP(W)$ times
\[
                  q^{-km}|\GL_k(\F_q)|
                          = q^{-\delta}c_{q,k}.
\]
Use \eqref{dualorder} to conclude. For $r=1$ this gives $1-c_{q,k}$, the probability that a prescribed square minor is singular. For $r=N$ the result is the probability of deficient rank.

There is also a direct check of the exponents. Suppose the forbidden minors form an ideal $H$, and scan columns from left to right, taking a column whenever it increases the span. On reaching rank $k$, write $S$ for the chosen indices. Every other independent $k$-set $T$ satisfies $s_j\le t_j$, since the column rank has reached $j$ by position $t_j$. Some forbidden minor is nonzero exactly when $S\in H$. For $s_0=0$, the probability of a given $S$ is
\[
 \prod_{j=1}^k
   (1-q^{-(k-j+1)})\,
   q^{-(s_j-s_{j-1}-1)(k-j+1)}
    = c_{q,k}q^{-\omega(S)} .
\]
Indeed each column skipped before success $j$ lies in a fixed $(j-1)$-space given the past. The exponent equality follows by counting the contribution of each skipped column to all later $s_i-i$. The ideal here is the reversal of the forbidden filter used with the standard flag. Reversing all columns is a permutation of the space of matrices.

\subsection{Simultaneous extension counts}

Fix a list of positive integers $a_1,\ldots,a_s$ and a dimension $t$. For each $W\le E_I$ of dimension $t$ consider the vector
\[
       \big(Z_{\F_{q^{a_1}}}(W),\ldots,Z_{\F_{q^{a_s}}}(W)\big).
\]
Theorem~\ref{sim} shows that every such vector is dominated coordinatewise by a vector of the form
\[
                     \big(P_J(q^{a_i})\big)_{i=1}^s
\]
for a single size-$t$ ideal $J\subseteq I$. Every coordinatewise nondecreasing objective on this vector can thus be optimized on the same finite collection. For example, with real coefficients $c_i\ge0$ the maximum of $\sum_i c_i Z_{\F_{q^{a_i}}}(W)$ is the maximum over these ideals of
\[
                         \sum_{S\in J}\sum_i c_i q^{a_i\omega(S)}.
\]
This conclusion allows competing sizes of fields. It does not require one ideal to maximize every objective. Signed differences of counts, such as those isolating points of an exact extension degree, require a separate argument.

\begin{corollary}\label{eventual}
For fixed $I,t$, one polynomial $P_J$ gives the maximum in \eqref{extform} for every prime power $q>|I|$. The same choice works at every extension of such a field.
\end{corollary}
\begin{proof}
Among the size-$t$ candidates choose the lexicographically greatest coefficient vector read from highest exponent to lowest. For $q>|I|$ all coefficients are digits strictly smaller than $q$. Their numerical order is therefore the chosen lexicographic order.
\end{proof}

The conclusion concerns the polynomial value. Distinct ideals can have equal coefficient vectors. The proof gives no reason to use lexicographic order at smaller $q$ without checking the comparison.

\section{Equality in the two compressions}\label{gains}

The comparison theorem can be used on an individual section. We give exact expressions for the losses to clarify what is required for a noncoordinate section to tie with an optimal coordinate section. All counts in this section are over $\F_q$.

\subsection{A single block separation}

Fix $W$ and $i$. In the notation of Lemma~\ref{onecol}, fix the $m-1$ other columns as a matrix $B$ and use subscripts $B$ on $u,L,M$. The subspace $W$ specifies a linear map
\[
                 \theta:\pi_0(W)\longrightarrow E_1/(W\cap E_1)
\]
by taking the class of a lift. Put $\overline L_B$ equal to $L_B$ followed by the quotient to this target. Define $\mathcal E_i(W)$ as the set of matrices $B$ such that
\[
 u_B\in\pi_0(W),\qquad \theta(u_B)\notin\im \overline L_B .
\]

\begin{proposition}\label{gainone}
The exact gain in the number of rational points is
\[
 Z_{\F_q}(B_i(W))-Z_{\F_q}(W)
      =\frac{1}{|\GL_k(\F_q)|}
                  \sum_{B\in\mathcal E_i(W)}q^{k-\rk\overline L_B}.
\]
\end{proposition}
\begin{proof}
For each $B$ with $u_B\in\pi_0(W)$ the old equation is $\overline L_Bx=\theta(u_B)$ and the new equation is $\overline L_Bx=0$. Their solution counts differ exactly in the stated cases. Sum the differences and divide as in \eqref{ordered}.
\end{proof}

For instance, equality holds for every $B$ if $\theta(u_B)$ always lies in the image when defined. This can happen for nonzero $\theta$. To see it, start with a space split at $i$ and change a matrix by adding a fixed multiple of column $j$ to column $i$. This induces an invertible linear transformation of the minors, fixing the omitting block pointwise and adding to the containing block a linear function of the omitting block. Inverting the column addition preserves all counts. Separating the transformed space at $i$ gives back the original space. This illustrates why a comparison which locates an optimum need not classify its entire orbit.

\subsection{A pair of columns}

Fix the other $m-2$ columns in Proposition~\ref{shift} and suppose the equations involving neither moving column are satisfied. Put $L=U+V$. Write $z(P,Q)$ for the number of pairs in $P\times Q$ satisfying all the remaining alternating equations, and write $r_\lambda(P,Q)=\rk B_\lambda|_{P\times Q}$. With $u$ such equations, the gain for this configuration is
\begin{align}
 z(C,T)-z(U,V)
  &= z(C,T)-z(C,L) \notag\\
  &\quad +\frac{|U|\,|V|}{q^u}
       \sum_\lambda \big(q^{-r_\lambda(C,L)}
                            -q^{-r_\lambda(U,V)}\big).
                      \label{gaintwo}
\end{align}
Every term on the right is nonnegative. The first difference is at least $|T|-|L|$, by setting $x=0$. Thus the gain vanishes if and only if
\begin{equation}\label{eqcrit}
                 T=L,\qquad
     r_\lambda(C,L)=r_\lambda(U,V)\quad\text{for every }\lambda .
\end{equation}
This criterion includes $u=0$. If any required equation on the frozen columns fails, both counts are zero and no condition is imposed.

\begin{example}
Forbid just $12$ and $34$ in a $2$ by $4$ matrix, again shifting $1$ to $4$. With columns $2$ and $3$ nonzero and proportional, $U=V$ is their common line. The lists of one-column tests have no common label. Hence $T=\F_q^2$ and $L$ is a line. The old count is $q^2$ and the new count is $q^3$. Here the rank term in \eqref{gaintwo} vanishes because there are no two-column equations. The gain comes from the first difference alone. Compare Example~\ref{skew}.
\end{example}

\subsection{A test for an individual optimum}

Fix the compression order of Theorem~\ref{sim}. An individual $t$-space $W\le E_I$ attains \eqref{extform} if and only if all three of the following tests succeed.
\begin{enumerate}
\item The final ideal has the largest value of $P_J(q)$ among size-$t$ ideals in $I$.
\item At each one-column step, $\mathcal E_i$ for the current subspace is empty.
\item At each shift, \eqref{eqcrit} holds for every frozen configuration satisfying the tests away from the two columns.
\end{enumerate}
Indeed the difference between the maximum and the initial count is the sum of the remaining deficit for the final ideal and the successive gains. Equations~\eqref{ordered} and \eqref{gaintwo} and Proposition~\ref{gainone} give the stated zero conditions. The test is finite but can involve many configurations. The advantage of the weight formula is that none of these equality tests is needed to find \emph{one} extremal section.

A direct upper bound for an arbitrary $W$ can sometimes be obtained before any shifts. Suppose that after the separation step the missing coordinates include $\nu$ pairwise disjoint $k$-sets. Their determinants use independent columns. By Lemma~\ref{onecol},
\[
                \Pr\{p(A)\in W\}\le (1-c_{q,k})^\nu .
\]
Equality is possible for a coordinate space with precisely those $\nu$ missing coordinates. This estimate depends on the actual pivots of $W$, whereas \eqref{random} assumes only a codimension.

\section{Two explicit ranges of weights}\label{ends}

The finite optimization admits formulas beyond the first run of consecutive powers. The argument gives a single list of ranks that is termwise optimal for every field in the indicated range.

\subsection{Partitions and their subdiagrams}

Identify $S$ with the partition
\begin{equation}\label{part}
               \lambda=(s_k-k,s_{k-1}-(k-1),\ldots,s_1-1).
\end{equation}
Its diagram fits in a rectangle of height $k$ and width $m-k$. Rows are left justified, weakly decreasing from top to bottom. Write $|\lambda|$ for its number of boxes. This is $\omega(S)$, and the order becomes inclusion of diagrams. The involution $S\mapsto S^*$ complements a diagram in the rectangle and rotates the result by $180$ degrees. Transposing all diagrams interchanges the dimensions of the rectangle and preserves ranks and inclusion.

For the rest of this section suppose $2\le k\le m-2$ and write
\[
                  a=\min(k,m-k),\qquad b=\max(k,m-k).
\]
We may use a rectangle of height $a$ and width $b$. For an ideal $J$ of partitions, let $\rho(J)$ be the list of its ranks in nondecreasing order, including repetitions. We write $\rho(J)\preceq\rho(J')$ for termwise comparison of lists of equal length.

\begin{lemma}\label{initial}
For any nonempty ideal of size $t$, the $i$th term of its rank list is at most $i-1$. For $t\le b+1$ the list $(0,1,\ldots,t-1)$ is attained.
\end{lemma}
\begin{proof}
Every partition of rank $s$ has a chain of subdiagrams, one of each smaller rank, obtained by successively removing a corner. All belong to the ideal. For attainment take the empty partition and the single rows of lengths $1,\ldots,t-1$.
\end{proof}

\begin{lemma}\label{inside}
Let $\lambda$ have width and height at least two and $R=|\lambda|$. There are at least two subdiagrams of each size $s$ with $2\le s\le R-2$. In particular,
\[
                          |\dn\lambda|\ge 2R-2.
\]
\end{lemma}
\begin{proof}
Give the boxes of $\lambda$ the order
\[
                  (i,j)\le(i',j')\iff i\le i',\ j\le j'.
\]
Subdiagrams are precisely the ideals of this poset of boxes. Suppose there is a unique ideal $A$ of $s$ boxes. In every linear extension the first $s$ boxes then form $A$. This forces every box in $A$ to precede every box outside $A$ in the partial order. In fact, two incomparable boxes can occur in either order in linear extensions, by imposing one of the two relations and then taking a linear extension.

Join incomparable boxes by edges. Besides the top left box and possibly the bottom right box of the bounding rectangle, all boxes belong to one connected component. Indeed $(1,2)$ and $(2,1)$ are adjacent. Every other noninitial box of the first row or first column is adjacent to one of these two. A box $(i,j)$ with $i,j\ge2$ is adjacent to $(1,j+1)$ if $j$ is less than the width, or to $(i+1,1)$ if $i$ is less than the height. The only remaining possible box is the bottom right one, which occurs precisely for a rectangle and then is the unique maximum.

No edge of this graph crosses from $A$ to its complement. A nonempty proper ideal includes the top left box and excludes the bottom right one when it exists. So a unique ideal of its size must have size $1$ or $R-1$. Counting one subdiagram at each of $0,1,R-1,R$ and at least two at each intervening rank gives the bound, also when $R=3$.
\end{proof}

\subsection{A maximal rank list}

\begin{theorem}\label{ranklist}
Let $t=b+1+j$ with $0\le j\le b-2$. Form the sorted list $L_t$ by adjoining to $0,1,\ldots,b$ one extra copy of each integer in
\[
                             2,3,\ldots,j+1 .
\]
Then $\rho(J)\preceq L_t$ for every size-$t$ ideal $J$ in the rectangle. There is such an ideal with rank list $L_t$.
\end{theorem}
\begin{proof}
For attainment take all single rows including the empty partition and the additional diagrams
\[
                            (1,1),(2,1),\ldots,(j,1).
\]
They form an ideal because subdiagrams of $(u,1)$ are rows of length at most $u$ and the shapes $(v,1)$ with $1\le v\le u$.

No member of $J$ has rank larger than $b$. A row or column fits this bound by its length. A diagram of rank $R\ge b+1$ using at least two rows and two columns would require at least $2R-2\ge 2b$ members by Lemma~\ref{inside}, whereas $t\le2b-1$.

For $0\le s<b$ it suffices to show that the number $A_s$ of members of rank at most $s$ satisfies
\begin{equation}\label{ranksmall}
          A_s\ge s+1+\min\{j,\max(0,s-1)\}.
\end{equation}
The right side counts the corresponding terms of $L_t$. Comparing these cumulative counts at each rank is equivalent to termwise comparison of the sorted lists. The cases $s=0,1$ follow from the empty diagram and the single box. Fix $2\le s<b$.

Suppose first that some member of $J$ is a row or column of length at least $s+1$. Transpose if needed to make it a row. The rows in $J$, including the empty diagram, contribute $s+1$ members to $A_s$. There are at most $b+1$ rows including the empty one, hence at least $j$ members off this axis. All those members contain $(1,1)$ in partition notation, the shape with two boxes in one column. If any has rank at least $s$, the interval from that two-box shape to this member contains a chain with ranks $2,\ldots,s$. If every off-axis member has smaller rank, all of them contribute, giving at least $j$ terms. Both alternatives give \eqref{ranksmall}.

Assume next there is no such row or column. If the largest rank $R$ is at least $s+2$, any diagram of that rank has width and height at least two. Lemma~\ref{inside} gives at least two subdiagrams of each rank from $2$ to $s$. This gives $A_s\ge2s$, as required. If $R\le s$, all $t$ members contribute.

The last case is $R=s+1$. If there is a unique member of that rank, $A_s=t-1=b+j\ge s+1+j$. Otherwise consider two distinct members of rank $s+1$. Each has width and height at least two. Their subdiagrams cover each rank from $2$ through $s-1$ at least twice by Lemma~\ref{inside}. They also give at least two distinct diagrams of rank $s$. Indeed, a common diagram of rank $s$ would have to be their entire intersection, so there is at most one such common diagram. A shape with only one immediate predecessor is rectangular, since it has only one removable corner. For a rectangle of width and height at least two, its predecessor has the same width and height, which determine the rectangle. Thus two distinct shapes cannot both have just the same sole predecessor. Again $A_s\ge 2s$. This covers all possibilities.
\end{proof}

The proof uses two partial orders. In Lemma~\ref{inside} an ideal of boxes gives a single partition. In Theorem~\ref{ranklist} an ideal of partitions gives a family of such diagrams. The inequality $2R-2$ counts diagrams.

\subsection{The resulting weights}

Put $[u]_q=1+q+\cdots+q^{u-1}$ and $[0]_q=0$. For $0\le t\le2b-1$, write
\[
             h=\min(t,b+1),\qquad j=\max(0,t-b-1).
\]
\begin{theorem}\label{endsformula}
For the full Grassmann code $C(k,m)$ with $2\le k\le m-2$ and $0\le t\le2b-1$,
\begin{align}
 d_t &=\sum_{i=0}^{h-1}q^{\delta-i}+
                      \sum_{i=2}^{j+1}q^{\delta-i}, \label{endone}\\
 d_{N-t}&=n-[h]_q-q^2[j]_q .                    \label{endtwo}
\end{align}
Empty sums are zero.
\end{theorem}
\begin{proof}
For $t>0$ use Lemma~\ref{initial} or Theorem~\ref{ranklist} to obtain a size-$t$ ideal with termwise greatest rank list. It maximizes the sum of $q$ to the ranks and minimizes the sum of $q$ to $\delta$ minus the ranks. Equations~\eqref{dualorder} and \eqref{mainwt} give \eqref{endone} and \eqref{endtwo}. At $t=0$ the identities are immediate.
\end{proof}

When $j=0$ the formulas recover the initial range of Nogin \cite{Nogin,GL} and the terminal range of Hansen, Johnsen and Ranestad \cite{HJR}. For $k=2$, $j=1$ in the stated range gives the transition found in \cite[Theorem~27]{GPP}. The further terms for $k=2$ may be compared with the large-field calculation in \cite[Remark~4.7]{GJPP}. The termwise proof works at the smallest field size as well. For $k=1$ or $m-k=1$ the poset is a chain and \eqref{mainwt} gives $d_t=\sum_{i=0}^{t-1}q^{\delta-i}$ for every $t$. For $k=m$ the code has a single point.

\begin{example}
For $k=3$, $m=8$ one has $N=56$, $\delta=15$, $b=5$. At $t=9$ formulas \eqref{endone} and \eqref{endtwo} give
\begin{align*}
 d_9&=q^{15}+q^{14}+2q^{13}+2q^{12}+2q^{11}+q^{10},\\
 n-d_{47}&=1+q+2q^2+2q^3+2q^4+q^5 .
\end{align*}
The construction uses the empty diagram, the five nonempty rows and the three additional shapes $(1,1),(2,1),(3,1)$.
\end{example}

The bound on $t$ in Theorem~\ref{endsformula} cannot be increased uniformly by one while retaining these expressions. In the same rectangle, adjoining $(4,1)$ at $t=10$ would give the list
\[
                  0,1,2,2,3,3,4,4,5,5 .
\]
The ten subdiagrams of $(3,3)$ have the same list with the last $5$ replaced by $6$. The latter ideal improves both objectives strictly for every $q$. In general the shape of the optimizer beyond these ranges is a separate combinatorial question.

\section{Schubert varieties and unions}\label{schub}

An ideal with a unique maximal element is $\dn\lambda$ for a partition $\lambda$. Its code has minimum distance $q^{|\lambda|}$ \cite{Xiang,GS}. Formula~\eqref{filterwt} recovers this at once, since the singleton filter is forced. We now determine precisely how far the consecutive powers of $q$ continue at this end of the hierarchy.

\subsection{Corner lengths}

Write $\lambda$ with $k$ parts, allowing zeros, set $\lambda_{k+1}=0$, and use the notation
\begin{align*}
   R&=|\lambda|,\qquad K_\lambda=|\dn\lambda|,\\
   L&=\max\big\{\lambda_1,\#\{i:\lambda_i>0\}\big\},\\
   c&=\max\left(\{0\}
          \cup\{\lambda_i-\lambda_{i+1}:1\le i\le k\}
          \cup\{\#\{i:\lambda_i=v\}:v>0\}\right).
\end{align*}
The number $L$ is the greater of width and height. The number $c$ is the largest number of boxes that can be removed from the outer corner in one fixed row or one fixed column. For example $\lambda=(5,5,3,2,2)$ has $R=17$, $L=5$ and $c=2$.

\begin{theorem}\label{corner}
For $C=C_{\dn\lambda}$ and $1\le r\le K_\lambda$,
\begin{equation}\label{cornerformula}
      d_r(C)\ \ge\ \sum_{i=0}^{r-1}q^{\max(R-i,0)}
\end{equation}
with equality exactly when $r\le c+1$. At the other end,
\begin{equation}\label{terminal}
             d_{K_\lambda-r}(C)\ge P_{\dn\lambda}(q)-[r]_q
\end{equation}
with equality exactly when $r\le L+1$.
\end{theorem}

\begin{proof}
Let $A$ be a size-$r$ filter in $\dn\lambda$. List its ranks as $w_1\ge\cdots\ge w_r$. Every member $\mu$ brings with it the entire interval $[\mu,\lambda]$, including a chain of all intermediate sizes. Hence $R-w_i\le i-1$. Together with nonnegativity and \eqref{filterwt} this proves \eqref{cornerformula}.

If $r>R+1$, equality would require two distinct empty diagrams. Otherwise equality requires ranks $R,R-1,\ldots,R-r+1$. Take a member $\mu$ of the smallest rank. The interval $[\mu,\lambda]$ has at least $r$ members. It must then be exactly a chain, constituting all of $A$.

This interval is the lattice of ideals of the skew diagram $\lambda\setminus\mu$ in the box order. Indeed an intermediate diagram is $\mu$ together with an ideal of the remaining boxes. The lattice is a chain exactly when the remaining boxes are totally ordered. If two boxes are incomparable, their principal ideals are incomparable. Conversely the ideals of a chain are its initial segments.

A totally ordered skew diagram of this form lies in one row or one column. If it contained two boxes strictly increasing in both coordinates, then the other two corners of their rectangle would also belong to $\lambda$ and be outside $\mu$, as the smaller of the given boxes is outside $\mu$. These two other corners would be incomparable. Thus every pair shares a row or column, forcing the whole diagram to lie on one of these lines. A one-row removal at row $i$ has length at most $\lambda_i-\lambda_{i+1}$, and every length up to this bound is possible. Apply the same argument to the transpose for a column removal. The consecutive differences of column heights count rows of each given positive length. This proves the criterion $r-1\le c$.

For \eqref{terminal}, a size-$r$ ideal has ranks at most $0,1,\ldots,r-1$ in the sense of Lemma~\ref{initial}. Equality requires a diagram of rank $r-1$ with just a chain of subdiagrams. That diagram must be a row or column, since a diagram using both a second row and a second column contains two distinct two-box shapes. Precisely the lengths up to $L$ are available. The empty diagram handles $r=1$.
\end{proof}

The lower bound \eqref{cornerformula} has the numerical form of the generalized Griesmer bound with minimum distance $q^R$. Its equality criterion depends on the lengths of the straight portions of the outer boundary of $\lambda$. In contrast, the terminal run depends only on the two extremes of the diagram. For the example just given, equality in \eqref{cornerformula} holds up to $r=3$, and equality in \eqref{terminal} holds up to $r=6$.

\subsection{Several maximal diagrams}

For an arbitrary nonempty ideal $I$, the first weight is
\begin{equation}\label{d1union}
          d_1(C_I)=\min_{\lambda\in\max I}q^{|\lambda|}.
\end{equation}
This is the Schubert union minimum distance of \cite{Pin}. The second weight already depends on how the components meet. For $|I|\ge2$, it is the minimum of the following available numbers.
\begin{itemize}
 \item $q^{|\lambda|}+q^{|\nu|}$ for two different maximal diagrams $\lambda,\nu$ of $I$.
 \item $q^{|\lambda|}+q^{|\lambda|-1}$ for a nonempty maximal $\lambda$ having an immediate predecessor $\mu$ contained in no other maximal member of $I$.
\end{itemize}
Indeed a two-element filter is either an incomparable pair of maximal members or a chain. In the latter case the two elements are consecutive, and the lower element can lie below no other maximum. Conversely these conditions on a chain make it a filter, since adding one box leaves no intermediate diagram.

As a simple example, take the ideal generated by $(3)$ and $(2,1)$ inside a two-by-three rectangle. Its six members have ranks $0,1,2,2,3,3$. The maximal element $(3)$ has only the predecessor $(2)$, shared with $(2,1)$. The predecessor $(1,1)$ is private to $(2,1)$. We obtain $d_1=q^3$ and $d_2=q^3+q^2$. If instead the two maxima are $(2)$ and $(1,1)$, the only predecessor is shared. Then $d_1=q^2$ and $d_2=2q^2$. These examples show why adding higher weights component by component would miss the effect of a shared subdiagram.

\section{Flags of subcodes}\label{flags}

Individual optimal sections can be very different from one another. A stronger problem asks for a nested family attaining prescribed support bounds. The usual chain condition on a code asks for a full flag of subcodes simultaneously attaining all its generalized weights \cite{WY}.

\begin{theorem}\label{flag}
Fix $0\le r_1<\cdots<r_u\le |I|$ and integers $b_1,\ldots,b_u$. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item There are subcodes $D_1\subset\cdots\subset D_u$ of $C_I$ with $\dim D_i=r_i$ and $|\supp D_i|\le b_i$.
 \item There are filters $A_1\subset\cdots\subset A_u$ in $I$ with $|A_i|=r_i$ and $P_{A_i}(q)\le b_i$.
\end{enumerate}
Consequently the chain condition is equivalent to the existence of one nested family of minimizing filters, one for each size.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{sim} to the annihilators $W(D_i)$ of Section~\ref{cells}. They decrease with $i$ and lie in $E_I$. The ideals $J(W(D_i))$ also decrease and lie in $I$. Take their complements $A_i$ in $I$. By \eqref{ann} and the count inequality, $P_{A_i}(q)\le|\supp D_i|$. Conversely the coordinate functions in each $A_i$ span a subcode with precisely the stated dimension and support size $P_{A_i}(q)$. The inclusions hold because they hold for the chosen sets of functions.
\end{proof}

The flag theorem also applies to an arbitrary finite partially ordered index set if the prescribed comparisons are weak inclusions and the dimensions respect the order. One applies the same map to every annihilator. The conclusion does not encode prescribed noninclusions, since incomparable spaces can become comparable.

\subsection{Two incompatible weights in every line Grassmannian of larger ambient dimension}

\begin{theorem}\label{failure}
For $m\ge5$, $C(2,m)$ admits no nested pair of optimal subcodes of dimensions $m-1$ and $\binom m2-m+1$. In particular it fails the chain condition over every finite field.
\end{theorem}
\begin{proof}
Here $b=m-2\ge3$ and $N=\binom{b+2}{2}$. We have $b+1<N-b-1$. Work in the two-by-$b$ rectangle and write $R_0$ for the ideal consisting of the empty diagram and all rows through length $b$.

At size $b+1$ the only ideal with consecutive ranks $0,\ldots,b$ is $R_0$. Indeed a diagram of rank $b$ with exactly $b+1$ subdiagrams must be a row or column by the last argument of Theorem~\ref{corner}. A column of this length does not fit. By Lemma~\ref{initial}, for every $q$ the consecutive list uniquely optimizes the rank list both for maximizing $\sum q^\omega$ and for minimizing $\sum q^{\delta-\omega}$. The strictness follows term by term if even one rank is smaller.

Thus the unique minimizing filter of size $b+1$ is $R_0^*=\{S^*:S\in R_0\}$ by \eqref{dualorder}. The unique minimizing filter of size $N-b-1$ is $\cP\setminus R_0$ by \eqref{mainwt}. But the diagram $(b,0)$ lies in $R_0$ and is fixed by complementation and rotation in the two-by-$b$ rectangle. It lies in $R_0^*$ and is missing from the larger filter. Theorem~\ref{flag} rules out any nested pair, including noncoordinate ones.
\end{proof}

For $m=4$ the two possible ideals of size three in the two-by-two rectangle differ by the choice of a row or a column of length two. Either can be extended to a full nested family, since the other sizes have unique ideals. The two candidates tie over every field. For $m=2,3$ the poset is a chain. Transposition of the rectangle preserves the weighted poset, so these results describe the chain condition also for $C(m-2,m)$ when $m\ge3$.

\subsection{An exact cost of nesting}

For $m=5$, consider flags with dimensions $4$ and $6$. Theorem~\ref{failure} forbids simultaneous equality. The extra cost in total support size is exactly computable. The sizes of the corresponding annihilators are $6$ and $4$, so their ideal point counts should be as large as possible subject to inclusion.

The size-four ideals in the two-by-three rectangle have rank lists
\[
                   (0,1,2,3),\qquad(0,1,2,2).
\]
The first ends at $(3)$, and the second has maximal shapes $(2)$ and $(1,1)$. At size six the lists are
\[
                (0,1,2,2,3,4),\qquad (0,1,2,2,3,3).
\]
The first ideal ends at $(2,2)$, and the second has maxima $(3)$ and $(2,1)$. These lists follow by taking the subdiagrams of the displayed maxima. For exhaustiveness, a size-six ideal with a rank-four member must contain all six subdiagrams of $(2,2)$, since $(3,1)$ alone requires seven. Without rank four all six available shapes of ranks at most three are required.

The second size-four ideal fits in the best size-six ideal, at loss $q^3-q^2$. The best size-four ideal fits in the second size-six ideal, at loss $q^4-q^3$. They cannot both be best, and each described pair is realizable. It follows from Theorem~\ref{flag} that
\[
 \min_{\substack{D_4\subset D_6\le C(2,5)\\ \dim D_i=i}}
       \big(|\supp D_4|+|\supp D_6|\big)
       = d_4+d_6+q^3-q^2.
\]
The strict penalty is a property of the code even though it was computed by studying only coordinate filters.

\section{Tensor products and sections of products}\label{products}

Wei and Yang \cite{WY} studied higher weights of product codes in terms of the component hierarchies. The chain condition is useful for assembling nested component subcodes. Further lower bounds for product codes were given by Schaathun and Willems \cite{SW}. In our setting the entire weighted poset is available, and it contains more information than the optimal value at each size. This enables a direct comparison with arbitrary sections of a product, even when the factors have no optimal flag.

\subsection{Coordinate system}

Take a positive number $v$ of pairs $(k_i,m_i)$ with $1\le k_i\le m_i$. For each pair form $\cP_i,E_i,G_i$ as in Section~\ref{intro}. Use independent vector spaces for the factors. Put
\begin{equation}\label{prodomega}
  \cP^\times=\prod_{i=1}^v\cP_i,\qquad
  E^\times=\bigotimes_{i=1}^v E_i,\qquad
  \omega^\times(S)=\sum_{i=1}^v\omega_i(S_i).
\end{equation}
The order is componentwise in the factors. Use the Segre embedding of the product of their Pl\"ucker images, sending a tuple of lines represented by $p_i$ to the line represented by $\bigotimes_i p_i$. This map is injective. For example, contractions against linear functionals on the other factors recover each of the lines.

For an ideal $I$ in $\cP^\times$ let $X_I^\times$ be the intersection of the product image with the projective coordinate span on $I$. Write $C_I^\times$ for its code. A point has a tuple of pivots $S$, one for each factor. Its $S$ coordinate is nonzero, and all its other nonzero coordinates are below $S$. It follows just as in \eqref{idealunion} that
\begin{align*}
    n_I^\times &=\sum_{S\in I}q^{\omega^\times(S)},&
    \dim C_I^\times&=|I|.
\end{align*}
For the dimension, take the tuple of coordinate planes corresponding to each $S\in I$. These points supply all the coordinate lines in the span. For the length, each tuple of pivot cells has a number of points equal to the product of the cell sizes.

If $I=I_1\times\cdots\times I_v$, then $X_I^\times$ is the full product of the $X_{I_i}$ in this embedding. Taking the tensor product of their generator matrices shows
\[
                        C_I^\times=\bigotimes_{i=1}^v C_{I_i}
\]
up to nonzero coordinate scalings and a permutation. For an arbitrary ideal $I$ the same description of $X_I^\times$ by cells still holds, and the code need not be a full tensor product.

\begin{theorem}\label{prod}
For any ideal $I\subseteq\cP^\times$,
\[
 d_r(C_I^\times)
    =\min_{\substack{A\ \mathrm{filter\ in}\ I\\|A|=r}}
                 \sum_{S\in A}q^{\omega^\times(S)}
                 \qquad(0\le r\le |I|).
\]
The simultaneous comparison of Theorem~\ref{sim} and the flag criterion of Theorem~\ref{flag} hold with these product coordinates.
\end{theorem}

\begin{proof}
Sample a uniform matrix $M_i$ of the indicated size for each factor, all independent. Use the vector
\[
                           p^\times=\bigotimes_i p(M_i).
\]
If any factor has deficient rank, this vector is zero and belongs to every subspace. Otherwise each tuple of row spaces is counted $\prod_i|\GL_{k_i}(\F_q)|$ times. This proves the analogue of \eqref{ordered}, with a common deficient term and a positive multiplier independent of the tested subspace. The same argument holds over any finite extension.

Choose one column in one matrix. With every other column in every matrix fixed, tensor coordinates omitting the chosen column in that factor are constant, and those including it are linear in that column. The proof of Lemma~\ref{onecol} applies without change. Processing every column of every factor separates the coordinate tuples, since their full membership patterns distinguish them.

For the shift stage, choose two column indices in one factor $i$. Pair tuple indices that agree away from $i$ and use the two possible single indices at $i$ as in Section~\ref{pairs}. Move a forbidden tuple to the larger index if that partner is absent. With all other factors fixed, the coordinate on a tuple is a minor in factor $i$ times a scalar
\[
                              \prod_{j\ne i}\det (M_j)_{S_j}.
\]
The scalar is the same on both members of a pair. In particular, a vanishing scalar erases both possible tests. Every remaining single-column condition can be paired using its full tuple label. Multiple copies of a functional with different labels cause no problem, since only inclusion of $U+V$ in the new common kernel is used. Conditions involving both columns remain alternating. The proof of Proposition~\ref{shift} thus gives the comparison even when many of the other minors vanish.

Finally use all within-factor shifts repeatedly. A change increases the sum of $\omega^\times$ on the forbidden family. A stable family is upward closed in each factor and hence is a filter of the product. The operations preserve containment, fix the coordinate spaces of ideals and work over all finite extensions. This gives the simultaneous comparison. Intersecting with the prescribed coordinate span and passing to annihilators proves the weight formula and the flag assertion.
\end{proof}

\subsection{Fibers and compatibility}

For two factors $I,J$, write $A_S=\{T\in J:(S,T)\in A\}$. The condition that $A$ be a filter in $I\times J$ is equivalent to
\[
  A_S\ \text{a filter in }J,\qquad
  S\le S'\ \Longrightarrow\ A_S\subseteq A_{S'}.
\]
The whole support cost is
\begin{equation}\label{fiber}
                           \sum_{S\in I}q^{\omega(S)}P_{A_S}(q).
\end{equation}
It follows that the weight at dimension $r$ is bounded below by
\begin{equation}\label{relax}
  \min_{(u_S)}
              \sum_{S\in I} q^{\omega(S)} d_{u_S}(C_J),
\end{equation}
where $0\le u_S\le |J|$ are integers increasing weakly with $S$ and summing to $r$. This lower bound is exact precisely if at least one minimizing choice of sizes has compatible minimizing filters as fibers. Indeed all multipliers in \eqref{fiber} are strictly positive and the minimizations are finite. In particular it is exact whenever $C_J$ satisfies the chain condition, by Theorem~\ref{flag}. When compatibility is unclear, Theorem~\ref{prod} allows optimization with the actual fibers retained.

For example take $I$ to be the chain of two points of ranks $0,1$ and $J=\cP(2,5)$. The prescribed fiber sizes $4,6$ are compatible as sizes. If the two fibers individually achieved $d_4,d_6$, they would contradict Theorem~\ref{failure}. The two options from the preceding section show that the minimum \emph{at these prescribed sizes} is
\[
                   d_4+q d_6+q^4-q^3 .
\]
Indeed the alternatives are a cost of $q^4-q^3$ in the first fiber or $q(q^3-q^2)$ in the second. This example concerns one feasible size vector. Other size vectors of the same total are allowed in the product weight.

\subsection{A small product with a nonchained factor}

Let the first factor remain the chain of ranks $0,1$ and let $D=C(2,5)$. For total dimension $5$ the possible size pairs are $(0,5),(1,4),(2,3)$. Each can use nested minimizing filters. For $(0,5)$ take the empty filter first. For the other pairs the initial weights through dimension four use one nested row construction after reversing the order. Write $d_i=d_i(D)$. From Theorem~\ref{endsformula},
\begin{align*}
 qd_5 &= q^7+q^6+2q^5+q^4,\\
 d_1+qd_4&=q^7+2q^6+q^5+q^4,\\
 d_2+qd_3&=q^7+2q^6+2q^5 .
\end{align*}
The first expression is smallest for all $q\ge2$. It is the fifth weight of $C(1,2)\otimes D$. This calculation uses only a short compatible portion of the hierarchy of $D$.

\section{Evaluating the finite optimization}\label{alg}

We give two recurrences. The first uses arbitrary elements of a poset, so it applies to all the unions and products just considered. The second uses a triangular array and is useful for two-planes. Both can retain a maximizing ideal as a certificate of attainment.

\subsection{A recurrence for a weighted poset}

Let $P$ be a finite poset with positive weights $w(x)$. Give each induced subposet the same weights, including those on elements no longer at their original height. Define
\[
        M(P,t)=
           \max_{\substack{J\text{ an ideal of }P\\|J|=t}}
                           \sum_{x\in J} w(x),
\]
with value $-\infty$ for $t<0$ or $t>|P|$ and $M(P,0)=0$. For $x\in P$, put $B=\dn x$, $U=\up x$ in the current poset and $w(B)=\sum_{y\in B}w(y)$.

\begin{proposition}\label{recur}
For $0\le t\le |P|$,
\begin{equation}\label{recursion}
 M(P,t)=\max\left\{
 \begin{aligned}
    &M(P\setminus U,t),\\
    &w(B)+M(P\setminus B,t-|B|)
 \end{aligned}\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Ideals missing $x$ miss every element of $U$, and $P\setminus U$ is an ideal. Ideals containing $x$ contain $B$. Removing $B$ from one leaves an ideal in the induced poset, and adjoining $B$ to any ideal there gives an ideal of $P$. The alternatives are disjoint and exhaustive.
\end{proof}

For the codes here take $P=I$ and $w(x)=q^{\omega(x)}$, or its product analogue. Carrying both branches in a tie gives the number of maximizing ideals. The count obtained this way concerns coordinate spaces of ideals for the given flag. The test in Section~\ref{gains} shows why it need not count all optimal sections.

To keep arithmetic symbolic, introduce one variable $u_s$ for each original rank $s$ and set
\[
           F_P(z,\mathbf u)
           =\sum_{J\text{ ideal of }P} z^{|J|}
                                 \prod_{y\in J}u_{\omega(y)} .
\]
Exactly the same decomposition gives
\begin{equation}\label{symbol}
 F_P= F_{P\setminus U}
               +z^{|B|}\Big(\prod_{y\in B}u_{\omega(y)}\Big) F_{P\setminus B},
 \qquad F_{\varnothing}=1.
\end{equation}
In particular a monomial with exponent vector $(a_s)_s$ in $[z^t]F_I$ represents the point-count polynomial $\sum_s a_s q^s$. Its coefficient counts the ideals with that rank distribution. One can discard a profile for maximum point counts if another sorted rank list dominates it termwise and is strictly greater somewhere. The same comparison works for the minimum in \eqref{dualorder}. Pruning by total rank sum alone would require a different justification.

A direct implementation of \eqref{recursion} by subset states has at most $2^{|P|}$ induced subposets, each requiring a vector of $|P|+1$ or fewer entries. Coordinates of a finite optimum have at most
\[
           1+\lceil\log_2(|P|+1)\rceil+
                      (\max\omega)\lceil\log_2 q\rceil
\]
bits when $P$ is nonempty. In particular the field enters through integer arithmetic, with no enumeration of subspaces over $\F_q$. Formula~\eqref{symbol} can be more expensive if many profiles survive.

\subsection{Strict row lengths for two-planes}

For $k=2$, use cells $(i,j)$ with $1\le i<j\le m$. A nonempty row $i$ of an ideal consists of the entries
\[
                   (i,i+1),\ldots,(i,i+\ell_i).
\]
Each such row forces the preceding one, when present in the triangle, to have at least $\ell_i+1$ entries. Thus the nonzero row lengths are a strictly decreasing positive sequence. Conversely, any such sequence with first term at most $m-1$ and zeros appended gives an ideal. For a prescribed containing ideal $I$ we impose the extra bounds $\ell_i\le L_i$, where $L_i$ is the length of its row $i$. This is the strict tableau description used for Grassmann codes in \cite[Section~3]{GJPP}.

The $\ell$ entries of row $i$ contribute
\[
               \sum_{u=1}^\ell q^{2i+u-3}
                        = q^{2i-2}[\ell]_q .
\]
Let $M_i(t,\ell)$ be the maximum sum through row $i$ with total $t$ and row $i$ of length $\ell$. Use $M_0(0,m)=0$ with all other initial states impossible. For $1\le i<m$ and $0\le\ell\le L_i$,
\[
 M_i(t,\ell)=q^{2i-2}[\ell]_q+
               \max_{h\in B_\ell} M_{i-1}(t-\ell,h),
\]
where $B_\ell=\{h:h>\ell\}$ for $\ell>0$ and $B_0=\{h:h\ge0\}$. Only available states in the preceding row are used. The recurrence follows by deleting the last row. Maximizing $M_{m-1}(t,\ell)$ over $\ell$ gives $M(I,t)$.

For each preceding total the maxima over $h$ can be stored as suffix maxima. Forming all vectors therefore takes $O(m^2(|I|+1))$ integer comparisons and additions, after tabulating the row contributions. Successive layers use $O(m(|I|+1))$ integers of storage. This supplies a polynomial bound for an arbitrary prescribed Schubert union of two-planes. For the unconstrained triangle, the number of possible ideals itself is $2^{m-1}$, since the positive row lengths can be any subset of $[m-1]$ written in decreasing order.

\subsection{A flag version}

For small posets one may test the chain condition without listing linear subspaces. At size $t$ keep precisely the ideals of value $M(I,t)$, and join a size-$t$ ideal to a size-$(t+1)$ ideal whenever they are nested. A path from the empty ideal to $I$ is equivalent to the chain condition by Theorem~\ref{flag}. For a weighted sum of the support sizes at prescribed dimensions, keep all ideals and assign to each relevant vertex $J$ the corresponding multiple of $P_I(q)-P_J(q)$. With nonnegative multiples, the shortest path has the least possible total cost for arbitrary subcode flags. Indeed every such flag can be compressed with no increase of cost and every chain can be refined by adding one minimal available element at a time.

\section{Three-planes in six dimensions}\label{tables}

The Schubert unions of $\Gr(3,6)$ were tabulated by Hansen, Johnsen and Ranestad in the extended account \cite[Section~9]{HJRlong}. Here we give a rank-list computation and turn the combinatorial maxima into the full weight hierarchy by Theorem~\ref{ext}. Throughout this section the rectangle is three by three and $\delta=9$, $N=20$. The rank generating polynomial is
\begin{align*}
  P_{\cP}(q)
   &=1+q+2q^2+3q^3+3q^4\\
   &\qquad +3q^5+3q^6+2q^7+q^8+q^9 .
\end{align*}

\subsection{A checkable enumeration}

For a compact record of the calculation, write a partition by concatenating its positive parts. Use $\epsilon$ for the empty diagram. Each row in the following array lists the partitions of a given rank, followed in the same order by the sets of their immediate predecessors. Deleting a corner gives the latter entries.
\[
\begin{array}{c|l|l}
\text{rank}&\text{partitions}&\text{predecessors}\\ \hline
 0&\epsilon&\varnothing\\
 1&1&\{\epsilon\}\\
 2&2,\ 11&\{1\},\ \{1\}\\
 3&3,\ 21,\ 111&\{2\},\ \{2,11\},\ \{11\}\\
 4&31,\ 22,\ 211&\{3,21\},\ \{21\},\ \{21,111\}\\
 5&32,\ 311,\ 221&\{31,22\},\ \{31,211\},\ \{22,211\}\\
 6&33,\ 321,\ 222&\{32\},\ \{32,311,221\},\ \{221\}\\
 7&331,\ 322&\{33,321\},\ \{321,222\}\\
 8&332&\{331,322\}\\
 9&333&\{332\}
\end{array}
\]
For a second way to reproduce the calculation of $F_{\cP}$ in \eqref{symbol}, take subsets of the displayed rows from top to bottom. If $A$ is a chosen subset at rank $s$, let $H_s(A)$ count partial ideals up through that rank, with monomials as in \eqref{symbol}, whose last subset is $A$. Start at rank zero with $H_0(\varnothing)=1$, $H_0(\{\epsilon\})=zu_0$. Write $\partial A$ for the union of the predecessor sets displayed for $A$. Then
\[
          H_s(A)=(zu_s)^{|A|}
                \sum_{B\supseteq\partial A} H_{s-1}(B).
\]
This tests all necessary downward inclusions because every comparison can be refined to covers. At most eight subsets occur in any one layer. Sum over the last layer.

We record the resulting lists up to size ten in Table~\ref{profiles}. A string represents the sorted ranks of one profile. A superscript in parentheses is the number of ideals with that profile, omitted for one. The $t=0$ entry is the empty list.
\begin{table}[htbp]
\centering
\caption{Profiles of ideals in the three-by-three rectangle.}
\label{profiles}
\small
\begin{tabular}{rlll}
\toprule
$t$ & Greatest list & Other lists & Maxima of one optimum\\
\midrule
0 &$()$ & & $\varnothing$\\
1 &$0$ && $\{\epsilon\}$\\
2 &$01$ && $\{1\}$\\
3 &$012^{(2)}$ && $\{2\}$\\
4 &$0123^{(2)}$ &$0122$ & $\{3\}$\\
5 &$01223^{(3)}$ && $\{21\}$\\
6 &$012234$ &$012233^{(3)}$ & $\{22\}$\\
7 &$0122334^{(4)}$ &$0122333$ & $\{211\}$\\
8 &$01223344^{(2)}$ &$01223334^{(3)}$ & $\{31,22\}$\\
9 &$012233445^{(2)}$ &$012233344^{(3)}$ & $\{32\}$\\
10 &$0122334456^{(2)}$ &$0122333444$ & $\{33\}$\\
   && $0122333445^{(3)}$ &\\
\bottomrule
\end{tabular}
\end{table}

For example, a six-member ideal with a rank-four member must contain every predecessor of that member. Shape $31$ forces the seven shapes $\epsilon,1,2,11,3,21,31$ and $211$ forces the transposed list. Shape $22$ forces exactly six. With no rank-four member, one chooses six from the seven shapes through rank three, omitting one of the three shapes of rank three. This gives the two profiles and both multiplicities in that row.

For each size shown the first profile dominates all alternatives termwise. There are $30$ ideals of sizes zero through nine in total and six more at size ten. The map $J\mapsto\cP\setminus J^*$ bijects ideals of sizes $t$ and $20-t$, giving $66$ ideals in all. The entries for $t=10$ include two maximizers, obtained by transposing $33$ and its subdiagrams.

\subsection{All weights and a second failure of nesting}

If $s_1,\ldots,s_t$ is the greatest list in the row for $t$, the two weights read
\begin{equation}\label{36formula}
       d_t=\sum_{i=1}^t q^{9-s_i},\qquad
       d_{20-t}=P_{\cP}(q)-\sum_{i=1}^t q^{s_i}.
\end{equation}
Both expressions apply simultaneously by \eqref{mainwt} and \eqref{dualorder}. For $t=10$ they agree. For example, the list of the ten subdiagrams of $33$ gives
\[
                  d_{10}=q^9+q^8+2q^7+2q^6+2q^5+q^4+q^3 .
\]
At $q=2$ the length is $1395$. The weights, including the two endpoints, are
\[
\begin{array}{c|rrrrrr}
 t&0&1&2&3&4&5\\ \hline
 d_t&0&512&768&896&960&1088\\
 d_{20-t}&1395&1394&1392&1388&1380&1376\\[3pt]
 t&6&7&8&9&10&\\ \hline
 d_t&1120&1184&1216&1232&1240&\\
 d_{20-t}&1360&1352&1336&1304&1240&
\end{array}
\]

There is no nested pair attaining $d_4$ and $d_6$ for any $q$. After taking the filters of Theorem~\ref{flag} and reversing the rectangle, such a pair would give nested minimizing ideals for \eqref{dualorder}. The four-member ideal would have to end at $3$ or $111$. The only six-member optimum ends at $22$ and contains neither. Thus the incompatibility asserted in the introduction persists even when the two orientations of the rectangle are interchangeable.

\section{Subsets of points and dual codes}\label{dual}

The maximum in Theorem~\ref{ext} also gives the least possible rank of a prescribed number of columns. This yields a direct description of every dual weight. We include the derivation to separate dual codes from the order reversal in \eqref{dualorder}.

\subsection{The rank profile}

Use $K=|I|$, $n=P_I(q)$ and abbreviate the right side of \eqref{extform} by $M_t$. The same notation applies to a product when ranks are added as in \eqref{prodomega}. We have
\[
                 M_0=0,\quad M_K=n,\quad d_{K-t}=n-M_t .
\]
The sequence $M_t$ is strictly increasing. To see this, take a maximizing ideal and adjoin any minimal remaining element. For $0\le s\le n$ put
\[
                 r_s=\min\{t:M_t\ge s\}.
\]
Then $r_s$ is the smallest rank of a set of $s$ columns of the generator matrix. Indeed every set of rank $t$ lies in a $t$-space. Conversely a section with $M_t\ge s$ contains $s$ columns whose rank is at most $t$. The section may be chosen as a Schubert union. In particular when $s=M_t$ the whole maximizing union has rank exactly $t$ and contains a coordinate basis.

\subsection{Duality by counting the gaps}

For $1\le j\le n-K$, the dual weight is
\begin{equation}\label{dualwt}
              d_j(C_I^\perp)=j+\min\{t:M_t-t\ge j\}.
\end{equation}
To prove this, restrict the generator matrix to $s$ columns. The words of the dual supported there are the linear dependencies on those columns. The largest possible dimension of this space is $s-r_s$. A support with at least $j$ dependencies therefore has $s\ge j+r_s$ and $M_{r_s}\ge s$. In the other direction, if $M_t\ge j+t$, choose any $j+t$ columns of a maximizing section. They have at least $j$ independent dependencies.

The numbers $M_t-t$ are nondecreasing from zero to $n-K$. The indices $j$ for which $t$ is the minimum in \eqref{dualwt} satisfy
\[
             M_{t-1}-(t-1)<j\le M_t-t.
\]
Consequently the dual weights contributed at $t$ are exactly
\[
                        M_{t-1}+2,\ldots,M_t ,
\]
with the interval empty if $M_t=M_{t-1}+1$. This is Wei duality \cite{Wei} in the present notation. Precisely the integers $M_s+1$ for $0\le s<K$ are omitted in $[1,n]$. They equal $n+1-d_{K-s}$.

For a nonempty ideal with $K\ge2$, $M_1=1$ and $M_2=1+q$. Indeed every ideal of size two consists of the minimum and an element of rank one. In fact for $1\le t<K$ the increment $M_{t+1}-M_t$ is at least $q$, since one may add a positive-rank element to a maximizing ideal. The dual thus starts with weight three and successive dual weights differ by one or two, in agreement with the incidence result of Pi\~nero \cite[preprint, Lemma~7.4]{Pin} for Schubert unions. For products the same argument requires only that the product poset have a unique minimum, which it does.

For $C(3,6)$ over $\F_2$, Table~\ref{profiles} gives $M_1=1$, $M_2=3$, $M_3=7$, $M_4=15$, $M_5=19$, $M_6=35$. Accordingly the first groups of dual weights are $\{3\}$, $5$ through $7$, $9$ through $15$, $17$ through $19$ and $21$ through $35$. The gap at $20$ records the full section count at $t=5$. The reversal of a diagram within the three-by-three rectangle in \eqref{36formula} stays within the original code, whereas \eqref{dualwt} describes a code of dimension $1395-20$.

\section{Further questions}\label{further}

The results separate three problems. First, arbitrary rational sections admit comparison with Schubert unions. Second, an extremal union must be selected among ideals of a given size. Third, one may wish to describe all linear sections tying with the best union. The first admits the same answer in all dimensions. The other two retain structure even for rather small rectangles.

For the second problem, the proof of Theorem~\ref{ranklist} exhibits an ideal that optimizes every increasing function of the individual ranks in the stated range. A general criterion for this stronger property would justify simultaneous optimization for many objectives. The polynomial argument of Corollary~\ref{eventual} gives eventual stability of the maximum for the specific cost $q^{\omega}$, leaving the small-field behavior to be determined.

For the third problem, equality requires compatibility of linear fibers in Proposition~\ref{gainone} and equality of all restricted ranks in \eqref{eqcrit}. A classification up to the natural linear group would have to describe how these conditions interact at successive steps. Even a solution for a prescribed maximizing ideal would give information beyond the weight hierarchy. The flag problem supplies a related test. Individual optima in different dimensions may fail to lie on a common flag, and Theorem~\ref{flag} reduces that question to containment among the maximizing ideals themselves.

\end{document}